\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathrsfs,amsmath,amssymb,amsthm,mathtools,esint}
\usepackage[letterpaper,textwidth=16cm,textheight=25cm,
            centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor,array,booktabs,xurl}
\definecolor{ink}{HTML}{194B65}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Atomic non-branching fails under compact group quotients},pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng},pdfsubject={Mathematics},pdfkeywords={Essential non-branching, metric quotient, optimal transport, warped products}}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\ifdefined\pdfinterwordspaceon\pdfinterwordspaceon\fi

\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}

\numberwithin{equation}{section}

\title[Atomic non-branching and compact quotients]{Atomic non-branching fails under compact group quotients}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
      \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
      \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
    \vskip 6pt
  \endgroup}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{.78\linespacing\@plus.25\linespacing\@minus.12\linespacing}%
  {.28\linespacing}{\normalfont\normalsize\bfseries\raggedright}}
\makeatother

\date{}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\E}{\mathbb E}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\Prob}{\mathbb P}
\newcommand{\Geo}{\operatorname{Geo}}
\newcommand{\OptGeo}{\operatorname{OptGeo}}
\newcommand{\MCP}{\operatorname{MCP}}
\newcommand{\vol}{\operatorname{vol}}
\begin{document}
\begin{abstract}
We construct a compact two-dimensional Ahlfors regular geodesic space with a free measure-preserving isometric circle action whose original space has a unique quadratic optimal geodesic map to every countably atomic target, but whose quotient fails essential non-branching already for a two-point target. We characterize the atomic non-branching property for a family of warped products glued along a common fiber, and show on compact doubling spaces that usual essential non-branching and its atomic variant are incomparable.
\end{abstract}
\maketitle

\section{Introduction}
Let $(X,d,m)$ be a metric measure space. Write $\Geo(X)$ for the constant-speed minimizing geodesics $\gamma:[0,1]\to X$, and $e_t(\gamma)=\gamma(t)$ for evaluation. A family of geodesics is called non-branching when any two of its curves agreeing on a nontrivial initial interval $[0,\varepsilon]$ with the same parametrization are identical on all of $[0,1]$. For probability measures $\mu_0,\mu_1$ of finite second moment, $\OptGeo(\mu_0,\mu_1)$ denotes the geodesic plans whose endpoint coupling minimizes quadratic transport cost, with marginals $\mu_0,\mu_1$. The usual essential non-branching property requires every such plan for $\mu_0,\mu_1\ll m$ to be concentrated on a non-branching family. Following Borza--Rizzi \cite[Definition 3.2]{BR}, the $\delta$-essentially non-branching property instead requires this conclusion for compactly supported $\mu_0\ll m$ and any finite atomic target $\mu_1$.

Rajala and Sturm \cite{RS} established essential non-branching and uniqueness of optimal transport for two absolutely continuous marginals in strong $\mathrm{CD}(K,\infty)$ spaces. Cavalletti and Mondino \cite{CM} obtained unique optimal maps from absolutely continuous sources under essential non-branching and the measure contraction property ($1<N<\infty$). Borza--Rizzi \cite[Section 3]{BR} introduced the atomic variant in connection with the sub-Riemannian minimizing Sard problem. For a compact group $G$ acting by measure-preserving isometries, the quotient has distance $d_*(Gx,Gy)=\inf_{g\in G}d(x,gy)$ and measure $m_*=\pi_*m$ under the orbit map $\pi$. Ordinary essential non-branching descends under such quotients \cite{GGKMS}. Borza--Rizzi's Theorems 4.1 and 5.3 concern discrete actions and local measure contraction under additional hypotheses, respectively. Their Remark 5.5 asks about the compact quotient transfer of atomic non-branching in the general setting. We answer it negatively, characterize the relevant common-fiber spaces and separate ordinary and atomic non-branching in both directions.

\begin{theorem}\label{main}
There exists a compact, two-dimensional Ahlfors regular geodesic metric measure space with a free measure-preserving isometric action of $S^1$ such that the original space is $\delta$-essentially non-branching but its metric measure quotient is not. In fact on the original space, for every absolutely continuous source probability and every countably atomic target probability, the quadratic optimal geodesic plan is unique and is induced by a measurable map from source points to geodesics. The quotient fails the non-branching requirement for an absolutely continuous source and an equally weighted two-point target.
\end{theorem}

The theorem is a consequence of a criterion on a more general common-fiber space. Let $T$ be a finite star tree with $k\ge3$ arms of lengths $l_i>0$, and $M$ a closed connected Riemannian manifold of dimension $d\ge1$. On each page $[0,l_i]\times M$ use the metric
\begin{equation}\label{warp}
 \dd r^2+w_i(r)^2g_M,
\end{equation}
where $w_i:[0,\infty)\to[1,\infty)$ is nondecreasing of class $C^{1,1}_{\mathrm{loc}}$, $w_i(0)=1$ and $w_i'(0)=0$. Identify all pages pointwise along their common zero fiber. Equip the resulting space $X$ with the length distance and a finite full-support reference measure equivalent to the sum of the product measures $\dd r\,\dd\vol_M$ of the pages, giving zero mass to their boundary fibers.

\begin{theorem}\label{criterion}
For this common-fiber space the following are equivalent:
\begin{enumerate}
\item For any distinct pages $i,j$, their warping functions do not agree on any common initial interval $[0,h]$ of positive length, $h\le\min(l_i,l_j)$.
\item For every countable set $F$ of possible endpoints, there is a Borel $m$-null set of starting points outside which all minimizing geodesics to $F$ form a non-branching family.
\item The space is $\delta$-essentially non-branching.
\end{enumerate}
Under these conditions the unique optimal geodesic map conclusion of Theorem~\ref{main} holds for every absolutely continuous source and countably atomic target.
\end{theorem}

\begin{theorem}\label{compare}
Usual essential non-branching and $\delta$-essential non-branching do not imply one another in the class of compact geodesic spaces with nonatomic doubling measures of full support. More precisely, the common-fiber example of Theorem~\ref{main} fails usual essential non-branching. For a finite equal-length star tree with at least three arms carrying nonatomic finite full-support measures, usual essential non-branching holds if and only if the radial measures of distinct arms are pairwise mutually singular. Such a tree always fails $\delta$-essential non-branching, and its radial measures can be chosen to yield a doubling measure.
\end{theorem}

Section~\ref{sec:geodesics} derives the geodesic equations, elapsed arclength and fiber travel in pairs of pages. Section~\ref{sec:criterion} proves Theorem~\ref{criterion}: equality of travel times into distinct destination pages restricts the incoming momentum to a countable set and confines the exceptional starting points to lower-dimensional Lipschitz images. Section~\ref{sec:unique} proves uniqueness of the optimal geodesic map via differentiability of fixed-endpoint costs and the two-point optimality inequality. Section~\ref{sec:examples} constructs the circle quotient, proves failure of local measure contraction, and establishes the incomparability in Theorem~\ref{compare} using measured star trees.

\section{Geodesics in the common-fiber space}\label{sec:geodesics}
\subsection{Length metric and two-page reduction}
Write a point of $X$ as $(a,z)$, with $a\in T$ and $z\in M$. The pages are equipped with \eqref{warp}; for an absolutely continuous curve in the topological product the length assigned by the warping is
\[
 \int\sqrt{|\dot a|_T^2+w(a)^2|\dot z|_{g_M}^2}\dd t,
\]
where $w(a)=w_i(r)$ for $a$ on arm $i$ at radius $r$ and $w(0)=1$. This integrand is between fixed positive multiples of the ordinary product metric speed, since all the warping functions are bounded above and below on the finitely many compact radial intervals. Taking the infimum over connecting curves yields a length metric bi-Lipschitz equivalent to the ordinary product length metric on $T\times M$. Conversely the product geodesic paths are admissible for this infimum, so the two-sided distance bounds hold globally. The space is compact, complete and geodesic: a minimizing sequence of parametrized curves with bounded lengths can be reparametrized with constant length speed; compactness and uniform equicontinuity give a uniformly convergent subsequence, and lower semicontinuity of metric length yields a minimizing curve.

The assigned speed agrees with the metric derivative for this length metric. Indeed near any fixed point $x$, the continuous positive warping function satisfies $w/w(x)\to1$ uniformly. Points sufficiently close to $x$ have near-minimizing paths lying within that neighborhood (a path leaving it pays at least the original product distance to its boundary). Thus local distances, divided by their scale, are bounded between $1\pm\varepsilon$ multiples of the distances in the product metric with factor $w(x)$ frozen on $M$. Letting $\varepsilon\downarrow0$ proves the speed equality at points with product metric derivatives. In particular the assigned length functional is the actual metric length for absolutely continuous curves. If the reference measure is the sum of the Riemannian page volumes $w_i(r)^d\dd r\,\dd\vol_M$, it is comparable to the product measure; the compact smooth fiber has volume of small balls comparable to $r^d$ with uniform constants, and the finite tree has length of small balls comparable to $r$. The bi-Lipschitz metric comparison then proves that $X$ is $(d+1)$-Ahlfors regular, including at the page boundaries.

For any two endpoints, choose two pages containing them, or one page plus any other if both endpoints lie in the same page. The projection of every remaining page to the common fiber, retaining its fiber point $z$, does not increase path length, since it decreases radial speed to zero and decreases the warping factor to one. If a curve having endpoints in the selected pages enters another page at positive radius, its radial coordinate on that page must change by a positive total amount to enter and leave. Thus on a set of positive length in its parameter interval its radial speed is nonzero, and there the projected length integrand is strictly smaller. Hence every minimizing curve remains in the selected pages. In particular a minimizing curve between two points of a single page cannot visit another at positive radius: choose the other selected page differently (possible because $k\ge3$), or simply project it to the given page's zero fiber.

Join the two pages as a signed radial interval, with coordinate $\rho\in[-l_j,l_i]$ and coefficient $W(\rho)=w_i(\rho)$ on the positive side and $W(\rho)=w_j(-\rho)$ on the negative side. The matching value and $w_i'(0)=w_j'(0)=0$ imply $W\in C^{1,1}_{\mathrm{loc}}$, and the metric is $\dd \rho^2+W(\rho)^2g_M$. Extend both sides to all real signed coordinates using the given functions on $[0,\infty)$. Retraction of the outer parts to the interval endpoints does not increase length, by monotonicity of the warping factors and deletion of the radial movement. Thus any minimizer in $[-l_j,l_i]\times M$ is a minimizer in the extended manifold $\mathbb R\times M$ with its $C^{1,1}_{\mathrm{loc}}$ metric, so the interior variational equations apply up to the outer endpoints.

\subsection{Conserved quantities and crossing times}
Take a unit-speed nonconstant minimizer in this signed-coordinate manifold. In local coordinates its energy first variation gives
\begin{equation}\label{ode}
 \nabla_s(W^2\dot z)=0,\qquad
 \ddot \rho=WW'|\dot z|_{g_M}^2,\qquad
 \dot \rho^2+W^2|\dot z|_{g_M}^2=1 .
\end{equation}
Here $s$ is arclength, a dot denotes derivative in $s$, and $\nabla_s$ is the covariant derivative of the fiber metric. To justify the first variation at the seam with $C^{1,1}$ coefficients, restrict to compact coordinate charts and use compactly supported variations of the energy. A unit-speed length minimizer minimizes energy on each fixed-time subinterval by the Cauchy--Schwarz inequality, with equality at its constant speed. Its coordinates are locally Lipschitz by metric comparison. The Euler--Lagrange equations hold weakly for the coordinate momenta $G_{ab}\dot\gamma^b$ (where $G$ is the product metric matrix); their weak derivatives are sums of bounded metric first derivatives times two velocities. Hence each momentum belongs locally to $W^{1,\infty}$ and has a Lipschitz representative, and multiplication by the Lipschitz inverse metric makes the velocities locally Lipschitz. The equations then give continuous velocity derivatives after substitution, hence the classical equations \eqref{ode}. 

The associated first-order system has locally Lipschitz right-hand side in positions and velocities, as the metric is $C^{1,1}$ and positive definite. Therefore position and velocity uniquely determine the trajectory locally, and by continuation on the full common interval.

The parallel momentum $W(\rho)^2\dot z$ has constant norm $q\ge0$. Combining this with unit speed gives the scalar equations
\[
 \dot \rho^2=1-\frac{q^2}{W(\rho)^2},\qquad
 \ddot \rho=\frac{q^2W'(\rho)}{W(\rho)^3}.
\]
If a geodesic starts in a page interior and reaches the common fiber $\rho=0$, necessarily $q\le1$ by the first equation and $W(0)=1$. Equality $q=1$ would force $\dot \rho=0$ at the fiber. With $W'(0)=0$, the solution with this state has $\rho\equiv0$ and follows the fiber geodesic; uniqueness backwards as well as forwards makes this incompatible with a page-interior starting point. Thus $q<1$, the radial derivative has a nonzero value at zero and in fact everywhere on the signed interval, since $W\ge1$. The crossing is transverse and happens only once; a geodesic cannot wait on the fiber, bounce back, or change fiber velocity at the seam. With endpoints in one page, such a crossing cannot occur, because it would put the curve at positive radius in another page and it would not return.

For a positive-radius part of a geodesic between the fiber and page $i$ at radius $r$, the elapsed arclength and the progressed distance along its fiber geodesic are respectively
\begin{equation}\label{clocks}
 L_i(r,q)=\int_0^r\frac{\dd \rho}{\sqrt{1-q^2/w_i(\rho)^2}},
 \qquad P_i(r,q)=\int_0^r\frac{q\dd \rho}{w_i(\rho)^2\sqrt{1-q^2/w_i(\rho)^2}} ,
 \quad 0\le q<1 .
\end{equation}
The first integral comes from $|\dot \rho|$, and the second from the fiber speed $|\dot z|=q/W^2$ times the same arclength differential. The parallel momentum fixes the fiber direction along a single fiber geodesic, though the fiber path may extend beyond its cut locus; the formula measures traveled length, not necessarily the fiber distance between endpoints. If $q=0$, the fiber point is constant and $P_i=0$. Reversing the radial motion leaves both positive elapsed quantities unchanged.

\begin{proposition}\label{prop:split}
Distinct minimizing geodesics from the same page-interior point, agreeing on a nontrivial common initial parameter interval, can split only when they cross the common fiber transversely into two distinct destination pages different from the starting page. Their lengths are equal and both endpoint radii are positive.
\end{proposition}
\begin{proof}
Consider two distinct geodesics on $[0,1]$ starting at the same point in a page interior and identical on a positive-length parameter interval. Their speeds are equal because the lengths of their common initial restrictions are equal at the same times; hence their total lengths and initial velocity vectors coincide. Initial-value uniqueness holds until they reach the common fiber, and also across it if their next pages coincide. The preceding analysis excludes splitting while remaining in one page, tangential departure from the fiber, waiting, and return to the initial page. Consequently the only possible splitting occurs at a transverse crossing at the same arclength, with the two continuations into distinct destination pages other than the starting page, both to positive endpoint radius. If one curve ends at the fiber, both have exhausted their equal total lengths there and cannot split. \end{proof}

The boundary and common fibers have zero reference measure and can be excluded from the source in the measure-theoretic statement.

\section{The atomic non-branching criterion}\label{sec:criterion}
\subsection{Travel-time equality yields only countably many momenta}
Assume condition (1) of Theorem~\ref{criterion}. Fix two endpoints of positive radii $r$ and $s$ in distinct destination pages $i,j$. By Proposition~\ref{prop:split}, two geodesics sharing their initial segment and splitting into these two pages must have equal remaining arclength time after the common crossing. The common segment already fixes their incoming momentum norm $q<1$. Hence
\begin{equation}\label{equality}
 L_i(r,q)=L_j(s,q).
\end{equation}
The functions of $q$ on both sides are real analytic on $(-1,1)$. Specifically, since $w_i\ge1$, the binomial expansion of $(1-z)^{-1/2}$ gives, uniformly on any compact subinterval of $(-1,1)$,
\[
 L_i(r,q)=\sum_{l\ge0}4^{-l}\binom{2l}{l}q^{2l}
                        \int_0^r w_i(\rho)^{-2l}\dd \rho .
\]
Uniform convergence follows by bounding $q^2/w_i^2$ by a fixed constant below one, so we may integrate term by term. 

If the functions in \eqref{equality} were identical, comparing the constant terms would give $r=s$. Comparing the remaining coefficients would yield equality of all moments of the pushforward of length on $[0,r]$ under $w_i^{-2}$ and $w_j^{-2}$. Both measures are supported in $[0,1]$, so by uniform polynomial approximation of continuous functions their moments determine the measures. The two functions $w_i^{-2}$ and $w_j^{-2}$ are continuous nonincreasing. Equality of their distributions forces their pointwise equality: for each level, their strict superlevel sets are initial intervals, so their lengths determine those intervals up to endpoints. If the values at some point differed, continuity and a rational level between the differing values would make the corresponding superlevel lengths different. At either endpoint continuity gives the same conclusion by a one-sided interval. Thus $w_i=w_j$ on $[0,r]$, contradicting condition (1).

Hence their analytic difference is not identically zero. Its zeros in $(-1,1)$ are isolated, and thus its zeros in $[0,1)$ are at most countable (there are finitely many in each compact subinterval strictly inside $(-1,1)$, unless there is an accumulation violating analyticity). The countable exceptional momentum set depends only on the two endpoint radii and the two warping functions. The analyticity in the momentum parameter $q$ follows from the binomial expansion: for this moment argument, continuity and monotonicity of $w_i,w_j$ suffice.

\subsection{The exceptional starting points have measure zero}
Let $x=(u,z)$ be a starting point in a third page $a$, and let $y_i=(r,z_i)$ be the first fixed endpoint. Fix one exceptional momentum $q$ solving \eqref{equality}. The fiber progression from $x$ to the common fiber, then from the fiber to $y_i$, has total length $P_a(u,q)+P_i(r,q)$ along the same fiber geodesic by \eqref{clocks}. Reversing that fiber geodesic from $z_i$ consequently shows that $x$ belongs to the image of the map
\begin{equation}\label{sweep}
 [0,l_a]\times S_{z_i}M\longrightarrow[0,l_a]\times M,
 \qquad
 (u,\xi)\longmapsto
 \left(u,\exp_{z_i}((P_a(u,q)+P_i(r,q))\xi)\right),
\end{equation}
where $S_{z_i}M$ is the unit sphere of the tangent space, and $\xi$ is the incoming fiber direction reversed. If $q=0$, the length is zero, the fiber point stays $z_i$, and the same formula applies with any unit direction. Its image is then the segment $[0,l_a]\times\{z_i\}$, which is null for the product volume since $d\ge1$ and a singleton in $M$ has zero volume. For fixed $q<1$, the integrands in \eqref{clocks} are uniformly bounded on the compact distance intervals, so these length functions are Lipschitz in $u$. The fiber exponential map is smooth and defined on the whole tangent space since $M$ is closed, and all arguments in \eqref{sweep} stay in a compact tangent ball. Consequently \eqref{sweep} is a Lipschitz map of a compact $d$-dimensional manifold with boundary (for $d=1$ the sphere has two points) in product coordinates. Its image is compact and has $(d+1)$-dimensional product measure zero: cover its domain in finitely many local charts by balls of radius $\eta$ of count $O(\eta^{-d})$, so their Lipschitz images have total $(d+1)$-dimensional Hausdorff cost $O(\eta)$. The product measure of the page is comparable locally to that Hausdorff measure, and the reference measure is absolutely continuous with respect to the product measure.

Now for a given countable set $F$ of possible endpoints, enumerate all pairs of distinct endpoints lying in different pages with positive radii; for each pair enumerate the countably many possible momenta from \eqref{equality}, and each of the finitely many starting pages different from the two destination pages. The union of the image sets \eqref{sweep}, together with all boundary and common fibers, is Borel and has zero reference measure. All possible splitting configurations for source points in page interiors were characterized in Proposition~\ref{prop:split}. If two geodesics starting outside this exceptional set and ending in $F$ have a common positive initial segment, they cannot split; hence they are identical. This proves condition (2) of Theorem~\ref{criterion}. In particular when an absolutely continuous source and a countably atomic target are specified, the restriction to these starting points and endpoints is a Borel geodesic family, because the endpoint evaluation maps are continuous. Any geodesic plan with those marginals assigns it full measure, independently of optimality. Taking finite atomic targets proves condition (3).

\subsection{Identical initial warps force branching}
Conversely suppose $w_i=w_j$ on a common initial interval $[0,h]$ with $h>0$, for distinct pages $i,j$. Choose $0<r<h$ and endpoints at radius $r$ on both pages with the same fiber coordinate $z_*$. In a third page choose an absolutely continuous source probability supported in its interior. For each source point choose a minimizing geodesic to the first endpoint. Its crossing into page $i$ is transverse and its radius in page $i$ increases monotonically from zero to $r$ by Section~\ref{sec:geodesics}, so the part after the crossing stays in the interval of identical warps. Change that destination portion to page $j$, keeping the radial coordinate and fiber travel at the same times. Its length is unchanged. Reversing the argument for geodesics to page $j$ shows the two distances from the same source point are equal and that the changed curve is minimizing. Thus every source point has a pair of geodesics to the two endpoints with the same total lengths, identical before the common crossing and different after it.

\begin{lemma}\label{lem:selection}
For any compact geodesic metric space $X$, there is a Borel map from $X\times X$ to $\Geo(X)$ selecting a minimizing geodesic with the specified endpoints.
\end{lemma}
\begin{proof}
The set $\Geo(X)$ with the uniform metric is compact by the Arzel`a--Ascoli theorem, since all geodesics have uniform Lipschitz constant at most $\diam X$ and the geodesic identities pass to uniform limits. The endpoint map is continuous onto $X\times X$. For each positive integer $n$ fix a finite closed cover of $\Geo(X)$ by sets of diameter at most $2^{-n}$. Within a prescribed endpoint fiber choose the first member of the first cover meeting it; at each next stage choose the first member of the new cover meeting the fiber and all previously chosen closed sets. The nonemptiness tests are Borel in the endpoint pair: for any fixed finite chosen history the required set in the compact geodesic space is closed, and hence its endpoint projection is compact. Induction over the countably many histories shows the choices are Borel. The nested nonempty compact intersections shrink to a unique geodesic. Choosing representatives in each finite cover gives Borel finite-stage approximations converging to it uniformly in the diameter error; their pointwise limit is the desired Borel selection.
\end{proof}
By Lemma~\ref{lem:selection} we choose the first path Borel measurably. The fixed page replacement map retaining the radial and fiber coordinates is continuous on the two-page subspace in the product topology, so the changed paths also depend measurably on the source.

Send half of each source point's mass along each of the two geodesics. Its target is the equally weighted two-point measure, and the static transport cost is independent of the choice of splitting because both squared distances from each source point are equal. Therefore this plan is optimal. In any full-measure geodesic family for it, for almost every source point both members of its pair must occur (apply the equality of full mass under the average of the two pushforwards). These distinct geodesics have a common nontrivial initial interval, so that family is not non-branching. This contradicts condition (3), proving (3) implies (1) and completing the equivalence.

\section{Uniqueness of optimal geodesic maps to countable atoms}\label{sec:unique}
We now assume the conditions of Theorem~\ref{criterion} and establish its stronger optimal-transport assertion. 

\noindent\emph{Step 1: Initial velocities via cost gradients.} For a fixed endpoint $y\in X$ define
\[
 c_y(x)=\tfrac12 d_X(x,y)^2 .
\]
On every open page this function is locally Euclidean-coordinate Lipschitz, since $d_X$ is bi-Lipschitz comparable there to the product metric and $X$ is bounded. Hence it is differentiable almost everywhere in local smooth coordinates by Rademacher's theorem. The reference measure is equivalent to the product volume, so the exceptional sets are $m$-null. At a differentiability point $x$ of that page, every minimizing geodesic $\gamma$ to $y$ at constant speed on $[0,1]$ has initial velocity
\begin{equation}\label{gradient}
 \dot\gamma(0)=-\nabla c_y(x),
\end{equation}
where the gradient uses the page metric at $x$. For $x=y$ this follows from the vanishing derivative of the squared distance to $x$ in local coordinates and the constant geodesic. Otherwise take a short initial subinterval $[0,\tau]$ contained entirely in an open page coordinate neighborhood. For any initial tangent vector $v$, vary the coordinate curve on this subinterval by a small multiple of a smooth variational field taking $v$ at time zero and zero at time $\tau$, keeping the later part unchanged. The resulting half-energy is an upper bound on $c_y$ at the varied starting point by Cauchy--Schwarz; at the original curve it equals $c_y$ since the geodesic has constant speed. Differentiating at zero variation and using differentiability of $c_y$, a differentiable upper bound touching at zero must have the same derivative. The first variation of half-energy is the boundary term $-\langle\dot\gamma(0),v\rangle$ because the interior Euler--Lagrange term vanishes by \eqref{ode}, and the other boundary term vanishes by the field choice. This proves \eqref{gradient} for every $v$.

\noindent\emph{Step 2: Null level sets of cost differences.} For a countable possible endpoint set $F$, discard the null sets of nondifferentiability of each $c_y$, $y\in F$, and also the exceptional set of condition (2). Call the remaining source points regular. At every regular source point, two geodesics to the same endpoint have equal initial velocities by \eqref{gradient}, hence a common initial segment by local uniqueness, and therefore are identical by condition (2). For distinct endpoints $y,z\in F$, every level set of $c_y-c_z$ has measure zero. Indeed if a level had positive reference measure, by equivalence with coordinate volume it would have a Lebesgue density point of that level in an open page where both costs are differentiable and the point is regular. The derivative of a differentiable scalar function at a density point of one of its level sets must be zero: otherwise a small open cone of directions on which the nonzero derivative is bounded away from zero would contain no points of that level for sufficiently small displacements, contradicting density one. By \eqref{gradient}, the two minimizing geodesics to $y,z$ then have equal initial velocities, hence a common initial segment and, by condition (2), are identical. This contradicts distinct endpoints and proves the null-level assertion.

\noindent\emph{Step 3: Optimal static couplings.} Compactness and continuity of the cost give existence of an optimal static coupling for every such pair of probability measures. Every optimal coupling has support satisfying the two-point inequality
\[
 c_{y_1}(x_1)+c_{y_2}(x_2)
 \le c_{y_2}(x_1)+c_{y_1}(x_2).
\]
If two support points violated it, continuity would give neighborhoods of both support pairs with a fixed positive cost gap under endpoint exchange. Both neighborhoods carry positive coupling mass. Choose equal positive submasses of these restrictions and replace their endpoint associations by their cross products with normalized marginals; the total source and target marginals remain unchanged while the cost decreases by the gap times the exchanged mass. This contradicts optimality and proves the inequality. For any fixed distinct $y,z\in F$, if both endpoints occur with a common source point in the support, then all such source points lie in a single level of $c_y-c_z$: apply the inequality in both orientations to any two such points. The preceding null-level assertion makes this set source-null. There are only countably many endpoint pairs, so outside a source-null set each source point is paired in the support with at most one endpoint from $F$. Disintegrating the coupling against the source measure, the conditional distribution is supported on $F$ and on the coupling fiber of its support almost everywhere. It is therefore a point mass at a single endpoint.

\noindent\emph{Step 4: Uniqueness of the lifted plan.} Lift an optimal static coupling to minimizing geodesics using Lemma~\ref{lem:selection}. This yields an optimal geodesic plan. Conversely any optimal geodesic plan has an optimal endpoint coupling. Its conditional distribution in the regular starting points must use a single endpoint and then a single geodesic to it, as proved above; hence the plan is induced by a measurable map from starting points to geodesics. Measurability can be seen directly by disintegrating on the compact geodesic space: the map taking a geodesic to its Dirac probability measure is continuous injective with compact image and continuous inverse onto that image, so an almost everywhere Dirac-valued measurable conditional law defines a measurable map after arbitrary extension on the null set. Finally if two different optimal plans existed, their equal mixture would remain optimal, yet its conditional distributions could be point masses only if the two plans' own conditional point masses agreed almost everywhere. They must therefore be equal. This completes the stronger uniqueness assertion.

\section{A compact group quotient and comparison of non-branching properties}\label{sec:examples}
\subsection{The circle quotient}
Take three arms each of length one, with fiber the unit circle $M=S^1$ and its standard Riemannian metric. On page $i=1,2,3$, let
\[
 w_i(r)=1+ir^2.
\]
These functions are nondecreasing and smooth, agree at zero with zero derivative, and no pair agrees on any interval of positive length starting at zero. Equip the space with the sum of the page area measures $w_i(r)\dd r\,\dd\theta$ with zero mass on the common and outer boundary fibers. By Section~\ref{sec:geodesics} the space is compact, geodesic, two-dimensional Ahlfors regular and its measure is nonatomic and has full support. By Theorem~\ref{criterion} it is $\delta$-essentially non-branching, with unique optimal geodesic maps to all countably atomic targets.

Let the group $S^1$ act by rotation on the circle fiber, leaving the tree coordinate fixed. It acts continuously and freely (the only rotation fixing a circle point is the identity), and preserves the Riemannian page metric and area, hence the full length metric and reference measure. The action is proper because the acting group and the space are compact. Its orbits are precisely the fibers over $T$. For two such orbits, the radial projection of every connecting curve has length at most that of the original curve, so the orbit distance is at least their tree distance. Conversely choose both endpoint fiber coordinates equal and travel along the minimizing tree path at this fixed fiber coordinate, attaining precisely the tree distance. Thus the orbit quotient is isometric to $T$, and its quotient measure on arm $i$ is $2\pi w_i(r)\dd r$.

In the quotient put the source probability equal to the uniform length measure on radii $[1/4,1/2]$ in the first arm, and take target $(\delta_{y_2}+\delta_{y_3})/2$ where $y_2,y_3$ are at radius $1/2$ in the other two arms. The source is absolutely continuous with respect to the quotient measure. Each starting point at radius $r$ has distance $r+1/2$ to both endpoints, so every coupling with this source and target has the same quadratic cost. In particular the plan sending half of each point along the unique tree geodesic to each endpoint is optimal. Its geodesic pair has total length $r+1/2$ and agrees until reaching the center at time $r/(r+1/2)>0$, then separates. Any full-measure geodesic family contains both members of the pair for almost every start, and cannot be non-branching. This proves Theorem~\ref{main}.

The same construction gives a free quotient counterexample with any nontrivial compact connected Lie group as fiber: give that group a left-invariant Riemannian metric and let it act on itself by left translation, preserving the metric and Riemannian volume. Each orbit is the full group fiber. In dimension $d$ the quotient density on the $i$-th arm is $\vol(M)w_i(r)^d\dd r$. All other arguments are unchanged. Taking $w_i=1+\epsilon i r^2$ for any $\epsilon>0$ shows that the required warping differences can be arbitrarily small in amplitude.

\subsection{Failure of the local measure contraction property}
We prove that the quotient of Theorem~\ref{main} fails $\MCP_{\mathrm{loc}}(K,N)$ for every $K\in\mathbb R$ and $1\le N<\infty$, and deduce from \cite[Theorem 5.3]{BR} that the original circle space fails these properties as well.

For verification, in an arbitrary sufficiently small center neighborhood of the quotient tree choose a fixed point $p$ of radius $R>0$ in the third arm. On each of the other two arms take the interval with radii $(a,2a)$, and call their union $A$. For small $a>0$, both these intervals and $p$ belong to that neighborhood. Let $\theta=3a/R<1$. At time $\theta$ on the unique geodesic from radius $u\in(a,2a)$ to $p$, the point lies on the third arm at radius
\[
 \theta(R+u)-u=\theta R-(1-\theta)u.
\]
It is positive, since $\theta R=3a$ and $u\le2a$, and less than $R$ for small $a$. Both original intervals map to exactly the same interval of length $(1-\theta)a$ in the third arm; denote it by $A_\theta$. The radial density on each arm approaches the same positive value $\vol(M)$ at zero, since $w_i(0)=1$. All radii in $A$ and $A_\theta$ tend to zero with $a$, so
\begin{equation}\label{half}
 \frac{m_*(A_\theta)}{m_*(A)}
 \longrightarrow\frac12 \quad(a\downarrow0).
\end{equation}
On the other hand, the measure contraction inequality applied to the normalized restriction of $m_*$ to $A$ with target $\delta_p$ has, in the notation of \cite[Definition 2.1]{BR}, the form
\[
 \frac{1}{m_*(A)}m_*\ge(e_\theta)_*
     \bigl(\tau_{K,N}^{(1-\theta)}(d(\gamma(0),\gamma(1)))^N\nu\bigr).
\]
Here $\nu$ is a geodesic plan from that source to $p$, necessarily supported on the unique tree geodesics, and $\tau_{K,N}^{(t)}$ is the usual distortion coefficient in that definition. Testing on $A_\theta$ gives
\[
 \frac{m_*(A_\theta)}{m_*(A)}
 \ge \inf_{R+a\le l\le R+2a}
            (\tau_{K,N}^{(1-\theta)}(l))^N .
\]
For $N>1$ choose $R$ sufficiently small to remain strictly below the positive-curvature cutoff when $K>0$. By the explicit sine, hyperbolic-sine or zero-curvature formulas for the coefficient, the right side tends uniformly to one as $\theta\to0$ and $l\in[R+a,R+2a]$ tends to $R$. For $N=1$ and $K\le0$ the coefficient is $1-\theta$, again tending to one; for $N=1$ and $K>0$ the positive-distance coefficient is infinite and the inequality already fails. This contradicts \eqref{half}. The choice of $R$ can be made in every sufficiently small neighborhood of the tree center, disproving the local property. 

For the circle action, the theorem of Borza--Rizzi \cite[Theorem 5.3]{BR} would transmit any local measure contraction property of the original space to its quotient: their hypotheses on the free connected compact abelian group and atomic non-branching are satisfied here. It follows that the original circle space fails $\MCP_{\mathrm{loc}}(K,N)$ as well. Thus the example distinguishes the general quotient question of Remark~5.5 from the additional hypotheses of Theorem~5.3.

\subsection{Atomic non-branching does not imply usual essential non-branching}
Return to the original common-fiber example. On page one let the source have uniform radius on an interval $[a,b]\subset(0,1)$ and independently normalized fiber volume. At each source $(r,z)$ send half to $(a+b-r,z)$ on each of pages two and three. Both target restrictions have uniform radial distributions on $[a,b]$ and normalized fiber volume, hence the total target is absolutely continuous with respect to the page measure. The prescribed directions have constant fiber point and total length $a+b$, since every cross-page path has length at least the sum of the two radii and this is attained by the radial path. In any competing coupling, the same lower bound by the sum of the two radii holds, and the expectation of that sum equals $a+b$ because both marginal radial means are $(a+b)/2$. Jensen's inequality makes its mean squared distance at least $(a+b)^2$, attained by the proposed plan. Thus the plan is optimal. Its two paths from each start have equal total length, agree until the common fiber, and then split. As before no full-measure family is non-branching. This proves failure of the usual property, with both marginals absolutely continuous. The countability of the target in Theorem~\ref{criterion} is essential; here the destination radius varies continuously with the source.

\subsection{A sharp tree criterion for the opposite implication}
Let $T$ now be a finite equal-length star tree with $k\ge3$, each arm of length one. Give the $i$-th arm a finite nonatomic full-support radial measure $\nu_i$ and give the center zero mass. We prove the assertion of Theorem~\ref{compare}.

If these radial measures are pairwise mutually singular, there exist pairwise disjoint Borel sets of radii $E_i$ with $\nu_i([0,1]\setminus E_i)=0$: for each pair choose disjoint full-measure carrier sets, and intersect for every index the finitely many corresponding sets. For any two absolutely continuous marginals, exclude center and tip endpoints of zero measure, and allow the target only at its arm's carrier $E_i$. In a tree minimizing paths between endpoints are unique. If two constant-speed tree geodesics starting at the same source point share a nontrivial initial interval and then split, they must travel toward the center on the same arm, reach it at the same time, and proceed along two distinct other arms. Equal total speeds imply equal endpoint radii on their two destination arms, which is impossible for disjoint $E_i$. A geodesic ending at the center cannot split further, and start points at the center were removed. Hence every geodesic plan with these marginals is concentrated on the described non-branching Borel family. In particular usual essential non-branching holds.

If two distinct radial measures $\nu_i,\nu_j$ are not mutually singular, they dominate a common nonzero finite measure: with respect to $\nu_i+\nu_j$, take the pointwise minimum of their densities. Normalize the resulting measure to a probability $\sigma$, which is absolutely continuous with respect to both and nonatomic. In a third arm take any probability absolutely continuous with respect to its radial measure, and call its radial law $\sigma_0$. Couple $u$ of law $\sigma_0$ and $r$ of law $\sigma$ antimonotonically, using the increasing quantile functions of the two radial probabilities at $t$ and $1-t$ for a uniform $t\in(0,1)$. This coupling minimizes $\E(ur)$ and hence $\E(u+r)^2$, since the individual second moments are fixed. To verify the minimization, for any thresholds $a,b\ge0$, any coupling has
\[
 \Prob(u>a, r>b)\ge
    \max\{0,\Prob(u>a)+\Prob(r>b)-1\}.
\]
Under the opposed quantile parameters, the two events are intervals at opposite ends of $(0,1)$, of lengths given by the tail probabilities, so their intersection attains this lower bound for every pair of thresholds. Tonelli's theorem gives $\E(ur)=\int_0^\infty\int_0^\infty\Prob(u>a,r>b)\dd a\,\dd b$, so the antimonotone coupling minimizes this expectation.

Conditional on this coupled pair $(u,r)$, choose destination arm $i$ or $j$ with equal probabilities and take the unique tree geodesic. The target is the half-mixture of $\sigma$ on those two arms and is absolutely continuous. Every competing coupling has distance exactly $u+r$ because source and target arms are different, and induces a coupling of the same radial marginals. The displayed antimonotone coupling is therefore quadratic optimal. For almost every $(u,r)$, the two destination paths have identical positive initial portion until the center, equal full lengths $u+r$, and different endpoints. Any full-measure geodesic set must contain both such paths for almost every pair; neither $u$ nor $r$ is zero with positive probability. Thus the ordinary essential non-branching property fails. This establishes the stated equivalence on measured star trees.

Irrespective of the radial measures, the two fixed atomic endpoints on arms $i,j$ with the same radius and the half-split plan from an absolutely continuous source on a third arm disprove $\delta$-essential non-branching, just as in the circle quotient. It remains to give a pairwise mutually singular example with doubling measure.

Use three arms with independent digit probabilities at each stage of the four-adic subdivision of $[0,1]$ on arm $i$. Give digits $0,1,2,3$ respectively the weights
\[
 (1/4,b_i,1/2-b_i,1/4),
 \qquad b_1=1/8,\quad b_2=1/4,\quad b_3=3/8.
\]
All the weights are positive and strictly smaller than one. Every cylinder interval has positive measure, proving full support, and the mass of a point is at most twice the maximal cylinder mass at any depth (including boundaries with two addresses), which tends to zero; hence the measures are nonatomic. By the strong law of large numbers, at almost every point with respect to arm $i$'s measure, the asymptotic frequency of digit one in its address is $b_i$. The ambiguous addresses occur only at countably many four-adic boundary points, of measure zero. The frequency carrier sets are Borel and disjoint for the three arms, proving mutual singularity.

At depth $n$, two consecutive four-adic cells within an arm have words differing by an increment of one digit followed by a tail of threes replaced by zeros. Since these outer digit weights are equal, the ratio of the two cell masses is determined by the adjacent digit weights in the increment and lies in $[1/3,3]$. Across the tree center the first cells of any arm at the same depth have mass $4^{-n}$, hence are exactly equal. 

Given a tree ball with center in any arm or at the center, of radius $0<R<1$, choose a mesh length $h=4^{-n}$ satisfying $R/8<h\le R/2$. Its intersection with at least one arm contains a full mesh interval, since there is a radial path of length at least $R$ there starting from or passing through the center of the ball; any interval of length at least $2h$ contains a full mesh cell. Since the radial measures are nonatomic, excluding a mesh boundary endpoint from the open ball does not affect the mass of the cell. The ball of radius $2R$ meets at most a fixed number of cells of this mesh, since each arm intersection has length at most $4R$ and $R/h<8$. All those cells are within a uniformly bounded chain of consecutive cells from the full cell of the smaller ball: follow the tree path between the intersections, crossing the center only if needed, with distance at most $3R$ plus at most two mesh lengths for cell endpoints. The adjacent-mass ratio then bounds each larger-ball cell by a fixed multiple of the smaller-ball cell's mass, independently of depth, arm and center. Summing the bounded number of cells proves a doubling inequality. 

For $R\ge1$, the smaller ball has mass bounded below by the positive minimum of finitely many smaller fixed-radius balls by compactness and full support, while the larger ball has total mass at most the finite total measure, so the doubling inequality remains uniform. This proves Theorem~\ref{compare} with compact geodesic doubling examples in both directions.

\section*{Declaration of AI assistance}
OpenAI's ChatGPT was used extensively in the mathematical exploration, development of proofs, computational checks, literature review, and preparation of this manuscript. The authors directed the research and selected the results presented in this work. The authors take full responsibility for the mathematical claims and the final manuscript.

\end{document}